\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Boomerangs in Polya's orchard, version 2},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{rust}{RGB}{173,80,45}

\newcommand{\dZ}[1]{\lVert #1\rVert}

\title{Boomerangs in P\'olya's orchard: \\ circular arcs see further than any power of \texorpdfstring{$\log(1/r)$}{log(1/r)} times \texorpdfstring{$1/r$}{1/r}}
\author{Vamshi Jandhyala}
\date{Version 2, January 2027}

\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
Place an open disc of radius $r$ at every nonzero point of the integer lattice. A straight ray from the origin is
blocked within distance about $1/r$; this is P\'olya's orchard problem. Joseph O'Rourke asked on MathOverflow how far
a circular arc from the origin can see, calling the answer $B(r)$. The first version of this note proved
$4/r-10<B(r)$ for $r\le1/3$ and $B(r)\le28/r^2$ for $r\le1/10$. Here we show that $rB(r)$ tends to infinity faster than any power of $\log(1/r)$:
\[
\liminf_{r\to0}\frac{\log\bigl(rB(r)\bigr)\,\log\log(1/r)}{\log(1/r)}\ \ge\ \frac{\log2}{3},
\]
and that $B(r)\le1/r^2$ for $r\le10^{-6}$. The arcs for the lower bound are very flat circles whose crossings of
the lattice rows are governed by a quadratic $tj^2/M$. Choosing the signs of the Legendre symbols of $t$ modulo the
primes of $M$ keeps every crossing away from the trees. An elementary version gives the constant $(\log2)/5$, and
short character sums to smooth moduli, following a remark of Lucia on MathOverflow, give $(\log2)/3$. The upper bound comes from computing exactly where a
lattice line meets the band of points within $r$ of the arc, at each rational tangent direction. We also show that, for fixed $c>0$ and all small $r$,
an arc reaching $c/r^2$ needs a radius between a constant times $1/r^2$ and
$r^{-2}\exp(100\log(1/r)/\log\log(1/r))$, and that for an absolute $\delta>0$ and all small $r$, outside a set of radii of measure at most $r^{-2+\delta}$ no arc
reaches $r^{-2+\delta}$. Whether $B(r)$ grows like a fixed power of $1/r$ strictly
between $1$ and $2$ remains open.
\end{abstract}

\section{The question}

Trees of radius $r$ stand at every lattice point except the origin, where you stand. Looking along a straight line you
can see to distance of order $1/r$ and no further. A ray of slope $2r$ stays at distance more than $r$ from every tree
out to distance about $1/(4r)$, and by Minkowski's theorem the $r$-neighbourhood of a segment of length $2R$
centred at the origin, of area $4rR+\pi r^2$, contains a nonzero lattice point once this area exceeds $4$. This is
P\'olya's orchard problem; Allen~\cite{Allen} found the sharp threshold for a finite circular orchard. O'Rourke~\cite{MO} asked what happens if sight may follow any
circular arc from the origin. The \emph{reach} of an arc is the supremum of the distances $D$ from the origin such that the arc, up to the first
point at distance $D$, stays at distance at least $r$ from every tree (the discs are open, so touching one is
allowed), and $B(r)$ is the supremum of the reach over all
arcs. An arc of radius $a$ never reaches beyond $2a$. Throughout, $N=1/r$.

The first version of this note~\cite{v1} proved $4N-10<B(1/N)$ for $N\ge3$, with an arc that threads the corridor
between two columns of trees, and $B(1/N)\le28N^2$ for $N\ge10$. It also found an arc reaching more than $151.995$ at $N=20$ (its reach computed in 60-digit arithmetic),
and it asked whether $B(1/N)/N\to\infty$ and whether $B(1/N)=o(N^2)$. A heuristic there suggested growth like
$N\log N$. This version answers the first question, refutes that heuristic, and improves the constant in the upper
bound. Weaker upper bounds of order $N^3$ have since been proved in Lean~\cite{LtS,metavert}.

The new arcs come from arithmetic. Take $M=105$ and $t=19$: the numbers $19j^2$ for $1\le j\le104$ leave remainders
modulo $105$ that all stay at least $6$ away from a multiple of $105$ (Figure~\ref{fig:residues}). We show that such
a gap turns into a flat circle that slips between the trees of $104$ consecutive rows, and that moduli with many
prime factors give gaps, and hence reaches, that grow faster than any power of $\log N$.

\begin{theorem}\label{thm:main}
\textup{(a)}
\[
\liminf_{N\to\infty}\frac{\log\bigl(B(1/N)/N\bigr)\,\log\log N}{\log N}\ \ge\ \frac{\log 2}{3}.
\]
In particular $B(1/N)/(N(\log N)^C)\to\infty$ for every fixed $C$.

\textup{(b)} $B(1/N)\le N^2$ for every real $N\ge10^6$.
\end{theorem}

Sections~\ref{sec:circle} and~\ref{sec:patterns} prove part (a) with $(\log2)/5$ in place of $(\log2)/3$ by an
elementary argument. Section~\ref{sec:small} supplies the improvement, and Section~\ref{sec:upper} proves part (b).
The two parts are independent. Section~\ref{sec:where} narrows down where an arc reaching a constant times $N^2$
could occur: only at radii $N^{2+o(1)}$ (Theorem~\ref{thm:large}), and then only on a set of radii of small measure
(Theorem~\ref{thm:almostall}).

\section{From squares modulo \texorpdfstring{$M$}{M} to a surviving arc}\label{sec:circle}

A circle through the origin that is very flat and tilted steeply crosses the horizontal lattice rows $y=j$ at points
$x(j)$ close to a quadratic $Aj-\alpha j^2$. If $A$ is an integer, the distance from $x(j)$ to the nearest lattice
column is governed by the fractional part of $\alpha j^2$. With $\alpha=t/M$ this is a question about the residues
$tj^2\bmod M$: if none of them is close to $0$, the arc passes between the trees of every row it meets.
Figure~\ref{fig:residues} shows a small example. Write $\dZ{u}$ for the distance from a real number $u$ to the
nearest integer.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=12cm,y=1cm]
  \fill[rust!18] (0,-0.35) rectangle (6/105,0.35);
  \fill[rust!18] (99/105,-0.35) rectangle (1,0.35);
  \draw[gray!70] (0,0) -- (1,0);
  \foreach \x in {0,1} {\draw (\x,-0.15) -- (\x,0.15); }
  \node[below] at (0,-0.2) {$0$};
  \node[below] at (1,-0.2) {$1$};
  \node[above,rust] at (3/105,0.35) {\small $H/M$};
  \node[above,rust] at (1-3/105,0.35) {\small $H/M$};
  \foreach \x in {0.0571,0.0952,0.1810,0.2000,0.2286,0.2952,0.3238,0.3810,0.4286,0.4667,0.5143,0.5238,
                  0.5810,0.6286,0.6571,0.6667,0.7143,0.7238,0.8000,0.8571,0.8667,0.8952,0.9143}
    {\fill[inkblue] (\x,0) circle (1.8pt); }
\end{tikzpicture}
\caption{The fractional parts of $19j^2/105$ for $1\le j\le104$ take $23$ distinct values, and none lies closer than
$6/105$ to an integer (shaded). By Lemma~\ref{lem:circle} this gives an arc that clears $104$ rows of trees.}
\label{fig:residues}
\end{figure}

\begin{lemma}\label{lem:circle}
Let $M\ge3$ be squarefree, let $1\le t<M$ be coprime to $M$, and let $1\le H<M$ satisfy
\[
\dZ{tj^2/M}\ge H/M\qquad(1\le j\le M-1).
\]
If $N\ge64M^3t^2/H^2$, then $B(1/N)\ge NH/32$.
\end{lemma}

\begin{proof}
Put $A=\lfloor NH/(4M)\rfloor$, $\alpha=t/M$ and $c=(A^2+1)/(2\alpha)$. Since $NH/(4M)\ge16M^2t^2/H\ge2$, we have
$A\ge NH/(8M)\ge8t^2M^2/H\ge2t$. Also $(A+1)/N\le H/(4M)+1/N\le H/(2M)$, because $N\ge4M/H$.

Consider the circle $x^2+y^2+2c(x-Ay)=0$, through the origin with centre $(-c,cA)$. For $0\le y\le M-1$ take the branch
\[
x(y)=\sqrt{c^2+2cAy-y^2}-c\ \ge0,\qquad x'(y)=\frac{cA-y}{c+x(y)}.
\]
Since $cA>M$, we have $0<x'(y)\le A$, with $x'(y)<A$ for $y>0$ (the upper bound is equivalent to $-y\le Ax$). The squared distance from the
origin is $x^2+y^2=2c(Ay-x)$, which increases with $y$ because $x'<A$ for $y>0$, so travelling up the branch moves away from
the origin.

The circle equation gives
\[
0\le Ay-x=\frac{\alpha(x^2+y^2)}{A^2+1}\le\alpha y^2,
\]
the last step because $x\le Ay$. Subtracting this from $\alpha y^2$,
\[
0\le x-(Ay-\alpha y^2)=\frac{\alpha\,(Ay-x)(Ay+x)}{A^2+1}\le\frac{\alpha\cdot\alpha y^2\cdot2Ay}{A^2}
\le\frac{2t^2M}{A}\le\frac H{4M}
\]
for $0\le y\le M-1$, using $A\ge8t^2M^2/H$ at the end. Since $Aj$ is an integer, for every integer $1\le j\le M-1$
\[
\dZ{x(j)}\ \ge\ \dZ{tj^2/M}-\frac H{4M}\ \ge\ \frac{3H}{4M}.
\]

Suppose the branch entered the disc of radius $1/N$ about a lattice point $(i,j)\ne0$ at a point $(x(y),y)$. Then
$|y-j|<1/N$, so $0\le j\le M-1$, and by the mean value theorem
$|x(j)-i|\le|x(j)-x(y)|+|x(y)-i|<A/N+1/N\le H/(2M)$. For $j\ge1$ this contradicts the last display. For $j=0$ it
gives $|i|<1$, so $(i,j)=(0,0)$, which carries no tree. Hence the whole branch survives, and its top point is at
distance at least
\[
x(M-1)\ \ge\ A(M-1)-\alpha(M-1)^2\ \ge\ (A-t)(M-1)\ \ge\ \frac A2\cdot\frac M2\ \ge\ \frac{NH}{32}. \qedhere
\]
\end{proof}

For $(M,t,H)=(105,19,6)$ the lemma applies from $N=742{,}938{,}000$ on. At that value, exact rational arithmetic
confirms that no tree lies within $1/N$ of the travelled branch on rows $0$ to $104$ (the far side of the same circle does pass close to trees, which does not matter), and that the branch ends at distance
$1.10\times10^9$, against the guaranteed $NH/32=1.39\times10^8$. At this size the corridor arc of~\cite{v1} still
does better. The lemma wins only once $H$ can be made large, which is what the next section does.

\section{Many obstructions at once}\label{sec:patterns}

Let $M$ be a product of $k$ distinct odd primes. By the Chinese remainder theorem, $tj^2\equiv h\pmod M$ has a
solution $j$ exactly when, at every prime $p\mid M$ with $p\nmid h$, the Legendre symbols satisfy
$\bigl(\frac tp\bigr)=\bigl(\frac hp\bigr)$. A residue $h\not\equiv0$ can therefore be kept out of reach of every
$tj^2$, for a unit $t$, by choosing the sign of $\bigl(\frac tp\bigr)$ wrongly at a single prime. With $k$ primes there are $2^k$ sign
patterns, and each small $h$ is compatible with only a $2^{-k}$ fraction of them, or a little more when $h$ shares
primes with $M$. This is the source of gaps $H$ exponential in $k$.

\begin{lemma}\label{lem:patterns}
Let $k\ge4$, let $M$ be a product of $k$ distinct odd primes, each greater than $k$, and let $H=2^{k-4}$. Then there is a sign pattern
$(\sigma_p)_{p\mid M}\in\{\pm1\}^k$ such that every $t$ coprime to $M$ with $\bigl(\frac tp\bigr)=\sigma_p$ for all
$p\mid M$ satisfies $\dZ{tj^2/M}\ge H/M$ for $1\le j\le M-1$.
\end{lemma}

\begin{proof}
We need $tj^2\not\equiv h\pmod M$ for all integers $0<|h|<H$, and also $tj^2\not\equiv0$. The latter holds because
$M$ is squarefree, so $M\mid tj^2$ forces $M\mid j$. For a fixed $h\ne0$, the congruence is solvable only if the
pattern agrees with $\bigl(\frac hp\bigr)$ at the $k-\omega(\gcd(h,M))$ primes of $M$ not dividing $h$. That is a
fraction $2^{-k}2^{\omega(\gcd(h,M))}$ of the patterns, and $2^{\omega(g)}$ is the number of divisors of a
squarefree $g$. Summing over $h$ and both signs, the fraction of patterns excluded is at most
\[
\frac2{2^k}\sum_{1\le h<H}\ \sum_{d\mid\gcd(h,M)}1\ \le\ \frac{2H}{2^k}\sum_{d\mid M}\frac1d
=\frac18\prod_{p\mid M}\Bigl(1+\frac1p\Bigr)\ \le\ \frac18\Bigl(1+\frac1k\Bigr)^k\ \le\ \frac e8\ <1.\qedhere
\]
\end{proof}

Every sign pattern is realised by some unit $1\le t<M$, by the Chinese remainder theorem. We also need primes of
moderate size.

\begin{lemma}\label{lem:primes}
For all sufficiently large $k$ there are $k$ distinct primes in $(k,10k\log k]$.
\end{lemma}

\begin{proof}
Let $n=\lceil4k\log k\rceil$. The exponent of a prime $p$ in $\binom{2n}n$ is
$\sum_{i\ge1}\bigl(\lfloor2n/p^i\rfloor-2\lfloor n/p^i\rfloor\bigr)$, and each term is $0$ or $1$ and vanishes once
$p^i>2n$. So $\binom{2n}n\le(2n)^{\pi(2n)}$. With $\binom{2n}n\ge2^n$ this gives
$\pi(2n)\ge n\log2/\log(2n)=(4\log2+o(1))k>2k$. At most $k$ of these primes are at most $k$, and
$2n\le10k\log k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a) with constant $(\log2)/5$]
Take $M$ to be the product of the $k$ primes of Lemma~\ref{lem:primes}. Then
$k\log k<\log M\le k\log(10k\log k)$, so $\log M=(1+o(1))k\log k$. Lemma~\ref{lem:patterns} and the Chinese
remainder theorem give a unit $t<M$ meeting the hypothesis of Lemma~\ref{lem:circle} with $H=2^{k-4}$, and
$64M^3t^2/H^2\le64M^5$. Fix $0<\eta<1/5$ and let
$k=\lfloor(1/5-\eta)\log N/\log\log N\rfloor$. Then $\log k=(1+o(1))\log\log N$, so
$\log M=(1/5-\eta+o(1))\log N$ and $64M^5\le N$ for all large $N$. Lemma~\ref{lem:circle} gives
$B(1/N)/N\ge H/32=2^{k-9}$, so the liminf in Theorem~\ref{thm:main}(a) is at least $(1/5-\eta)\log2$. Let
$\eta\to0$.
\end{proof}

\section{Small multipliers}\label{sec:small}

The loss in the last proof is the crude bound $t<M$: Lemma~\ref{lem:circle} needs $N$ of size $M^3t^2$. If every sign
pattern has a representative $t\le M^\epsilon$, the requirement drops to $N\ge64M^{3+2\epsilon}$. The same argument
with $k=\lfloor(1/(3+2\epsilon)-\eta)\log N/\log\log N\rfloor$ then gives the constant $(\log2)/(3+2\epsilon)$,
and letting $\epsilon\to0$ gives $(\log2)/3$. The rest of this section proves the following, where $M$ is the product of any $k$ distinct primes in
$(k,10k\log k]$, as supplied by Lemma~\ref{lem:primes}. Constants may depend on the fixed $\epsilon$. Note that every prime factor of $M$ is at most
$10k\log k=M^{o(1)}$.

\begin{theorem}\label{thm:small}
Fix $0<\epsilon<1$. For all sufficiently large $k$, every sign pattern $(\sigma_p)_{p\mid M}$ is realised by a unit
$1\le t\le M^\epsilon$.
\end{theorem}

Theorem~\ref{thm:small} is not new in substance. Lucia~\cite{Lucia} remarked on MathOverflow in 2015 that when every
prime factor of $q$ is at most $q^{o(1)}$, the Graham--Ringrose bound puts the least positive integer of every coset of a subgroup of
small index in $(\mathbb Z/q\mathbb Z)^*$ below $q^\epsilon$, and applied this to the squares modulo a product of the
first $n$ odd primes, with every sign pattern. We give the details for our moduli.

How large an integer must be to realise every sign pattern at $k$ given odd primes is Problem~1 of Hanson, Vaughan
and Zhang~\cite{HVZ}, who show that it is small for all but few odd squarefree moduli satisfying an eligibility condition on their proper divisors. Their bound has the shape $(\log q)^{ak}$ for
a fixed $a$, which for our moduli is a fixed power of $M$. Theorem~\ref{thm:small} uses instead that our moduli are
smooth. A related question, the least squarefree $r>1$ coprime to $n$ that is a quadratic residue modulo $n$, is
studied by Soundararajan and Vargas~\cite{SCV}: it is at most $Ck^24^k$ when $n$ has $k$ odd prime factors, and it can
be as large as $4^{k-Ck/\log k}$.

Theorem~\ref{thm:small} reduces to a statement about short sums of the characters $\chi_q=\prod_{p\mid q}\bigl(\frac\cdot p\bigr)$ for $q\mid M$,
which are primitive characters to the squarefree moduli $q$. For smooth squarefree moduli such sums show a power
saving over intervals as short as a small power of the modulus; this is the $q$-analogue of van der Corput's method
due to Graham and Ringrose~\cite{GR}. We use it in the form of~\cite[Corollary~12.14]{IK}, as stated
in~\cite[Lemma~4]{PS}: \emph{if $\chi$ is a primitive character to a squarefree modulus $q>1$ whose prime factors are
all at most $T^{1/9}$, and $r$ is an integer with $T^r\ge q^3$, then for every real $A$}
\begin{equation}\label{eq:GR}
\Bigl|\sum_{A<n\le A+T}\chi(n)\Bigr|\ \le\ 4T\,\tau(q)^{r/2^r}\,q^{-1/(r2^r)},
\end{equation}
where $\tau(q)$ is the number of divisors of $q$. The counting argument below follows the same route as Pomerance and
Shparlinski's study of pseudosquares~\cite[Section~2]{PS}, where the residue pattern is prescribed at every odd prime up
to a bound.

\begin{lemma}\label{lem:short}
There is $c_\epsilon>0$ such that for all large $k$, every $q\mid M$ with $q>1$, every $T\ge M^{\epsilon/2}$ and every
interval $I$ of at most $T$ integers,
\[
\frac1T\Bigl|\sum_{n\in I}\chi_q(n)\Bigr|\ \le\ M^{-c_\epsilon}.
\]
\end{lemma}

\begin{proof}
If $I$ has fewer than $M^{\epsilon/4}$ integers, the sum is at most $M^{\epsilon/4}\le TM^{-\epsilon/4}$. If
$q\le M^{\epsilon/8}$, complete periods of $\chi_q$ sum to zero by the Chinese remainder theorem, so the sum is at
most $q\le TM^{-3\epsilon/8}$. Otherwise let $T'\ge M^{\epsilon/4}$ be the number of integers in $I$ and
$r=\lceil12/\epsilon\rceil$. Every prime factor of $q$ is at most $10k\log k=M^{o(1)}\le T'^{1/9}$, and
$T'^r\ge M^3\ge q^3$. So~\eqref{eq:GR} applies and gives at most
$4T\,\tau(q)^{r/2^r}q^{-1/(r2^r)}\le4T\,2^{k}M^{-\epsilon/(8r2^r)}$, using $\tau(q)\le2^k$. Since
$2^k=M^{o(1)}$, any $c_\epsilon<\epsilon/(8r2^r)$ works for large $k$.
\end{proof}

\subsection{Counting representatives}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Let $U=\lfloor M^\epsilon\rfloor$. The number of units $t\le U$ with $\chi_p(t)=\sigma_p$ for all $p\mid M$ is
\[
2^{-k}\sum_{t\le U,\ (t,M)=1}\ \prod_{p\mid M}\bigl(1+\sigma_p\chi_p(t)\bigr)
=2^{-k}\sum_{q\mid M}\Bigl(\prod_{p\mid q}\sigma_p\Bigr)\sum_{t\le U,\ (t,M)=1}\chi_q(t).
\]
The term $q=1$ counts the units up to $U$: by inclusion--exclusion it is $U\prod_{p\mid M}(1-1/p)+O(2^k)$, and the
product is at least $(1-1/k)^k\ge1/4$. For $q>1$ the character already vanishes off the units of $q$, and removing
the primes of $M/q$ by inclusion--exclusion gives
\[
\sum_{t\le U,\ (t,M)=1}\chi_q(t)=\sum_{d\mid M/q}\mu(d)\chi_q(d)\sum_{n\le U/d}\chi_q(n).
\]
When $U/d\ge M^{\epsilon/2}$, Lemma~\ref{lem:short} bounds the inner sum by $O(UM^{-c_\epsilon})$, and otherwise it
is at most $M^{\epsilon/2}$. There are at most $4^k=M^{o(1)}$ pairs $(q,d)$, so the total error is
$O\bigl(4^k(UM^{-c_\epsilon}+M^{\epsilon/2})\bigr)=o(U)$. The count is therefore at least $2^{-k}(U/4-o(U))>0$ for
large $k$.
\end{proof}

With Theorem~\ref{thm:small} in place of the bound $t<M$, the argument at the end of Section~\ref{sec:patterns}
proves Theorem~\ref{thm:main}(a): first take the liminf with $\epsilon$ and $\eta$ fixed, then let both tend to zero.

\section{The upper bound}\label{sec:upper}

Suppose $N\ge10^6$ and some arc survives to reach $D>N^2$. Keep only its outbound part, with radius $a$ and turn
$\theta\le\pi$, so $D=2a\sin(\theta/2)$. By reflection it turns counterclockwise. Put $A=a/N^2$; since $D\le2a$, we
have $A>1/2$.

\emph{Nearly straight arcs.} If $a\ge4N^3$, the closed rectangle along the initial tangent with half-length $L=3N/2$
and half-width $2/(3N)$ has area $4$, so by Minkowski's theorem~\cite[Ch.~III]{Cassels} (the idea of Willie Wong's comment on the question~\cite{MO}) it contains a lattice point
$z\ne0$, and we may take $z$ ahead of the origin ($z$ cannot lie on the perpendicular axis, where it would have length
below $1$). Over longitudinal distance $L$ the arc stays within $a-\sqrt{a^2-L^2}\le L^2/(1.99a)<0.29/N$ of the
tangent, so it passes within $(2/3+0.29)/N<r$ of $z$ while its distance from the origin is at most $L+r<N^2$. So
$a<4N^3$, that is $A<4N$. Also $\theta>10/\sqrt a$, since otherwise $D\le a\theta\le10\sqrt a<20N^{3/2}<N^2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
  \def\a{9}
  \begin{scope}
    \clip (-4.6,-0.8) rectangle (4.6,1.6);
    \fill[inkblue!10,even odd rule] (0,\a) circle (\a+0.35) (0,\a) circle (\a-0.35);
    \draw[inkblue,thick] (0,\a) circle (\a);
    \draw[inkblue!60,dashed] (0,\a) circle (\a+0.35);
    \draw[inkblue!60,dashed] (0,\a) circle (\a-0.35);
  \end{scope}
  \draw[->] (-4.6,0) -- (4.8,0) node[right] {\small along $v$};
  \draw[rust,thick] (-4.6,0.55) -- (4.6,0.55);
  \node[rust,right] at (4.6,0.55) {\small height $d$};
  \pgfmathsetmacro{\S}{2*\a*0.55-0.55*0.55+0.35*0.35}
  \pgfmathsetmacro{\W}{2*\a*0.35}
  \pgfmathsetmacro{\lo}{sqrt(\S-\W)}
  \pgfmathsetmacro{\hi}{sqrt(\S+\W)}
  \draw[rust,line width=2.4pt] (\lo,0.55) -- (\hi,0.55);
  \draw[rust,line width=2.4pt] (-\hi,0.55) -- (-\lo,0.55);
  \fill (0,0) circle (1.5pt) node[below] {\small tangency};
  \node[inkblue] at (-3.6,1.35) {\small arc};
\end{tikzpicture}
\caption{Near a point of the trimmed arc where it is parallel to a primitive vector $v$, the first lattice line parallel to $v$ at height
$d$ lies within $r$ of the circle exactly where $S-W<x^2<S+W$: two open windows (thick) when $S\ge W$, one when $S<W$. If a window is longer
than the spacing $|v|$ of lattice points on the line, it holds a tree that the arc meets.}
\label{fig:annulus}
\end{figure}

\begin{lemma}\label{lem:annulus}
Remove $5/\sqrt a$ from each end of the interval of tangent directions of the arc, leaving a closed interval $I$. Let
$Q=2A$ if $A\le10$ and $Q=5A/4$ if $A>10$. Then $I$ contains the direction of no primitive lattice vector of length at
most $Q$.
\end{lemma}

\begin{proof}
Suppose $v$ is primitive, of length $m\le Q$, with direction in $I$. Use coordinates with the point of tangency at
the origin, $v$ along the first axis, and the centre at $(0,a)$. The lattice points lie on lines parallel to $v$,
$1/m$ apart, with points spaced $m$ along each (if $P$ is the point of tangency, the transverse coordinate of a lattice point $z$ is $\det(v,z-P)/m$, and $\det(v,z)$ takes every integer value, each along a coset of $\mathbb Zv$). Take the first such line on the inward side, at
height $0\le d<1/m$, and put $S=2ad-d^2+r^2$ and $W=2ar$. A point $(x,d)$ is within $r$ of the circle exactly when
$S-W<x^2<S+W$ (Figure~\ref{fig:annulus}).

If $S<W$, the window is an interval of length $2\sqrt{S+W}\ge2\sqrt W$, and $4W=8AN>m^2$, since $m^2\le400$ when
$A\le10$ and $m^2\le25A^2/16<8AN$ when $A>10$. If $S\ge W$, the window on the positive side has length
\[
\sqrt{S+W}-\sqrt{S-W}=\frac{2W}{\sqrt{S+W}+\sqrt{S-W}}>\frac W{\sqrt S},
\]
by strict concavity of the square root, and $m^2S\le W^2$. Indeed, for $A\le10$, $S$ increases with $d$, so
$m^2S\le2am-1+m^2r^2\le2am\le4aA=W^2$. For $A>10$,
$m^2S/W^2\le m/(2A)+m^2/(4a^2)\le5/8+25/(64N^4)<1$. In every case an open window of length greater than $m$
contains a lattice point.

That point has $x^2<S+W<4a$ and lies below height $1<a/2$, so its radial projection onto the circle is within angle
$\arctan(2\sqrt a/(a/2))<4/\sqrt a$ of the tangency. Because of the trimming, the projection lies on the travelled arc,
at turn greater than $1/\sqrt a$ from the start, hence at distance at least $2a\sin(1/(2\sqrt a))\ge2\sqrt a/\pi>r$
from the origin. So the lattice point is not the origin, and the arc comes within $r$ of it, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Since $Q\ge1$, the four axis directions are among the primitive directions of length at most $Q$, so $I$ lies in a
gap of angle $\gamma\le\pi/2$ between consecutive such directions, bounded by vectors $v,w$ of lengths $m,n$. The triangle with vertices $0,v,w$ contains no other lattice point, by convexity, primitivity and adjacency, so by
Pick's theorem it has area $1/2$ and $\det(v,w)=1$ (this is the Farey lemma of~\cite{v1}; a related fact in the orchard
setting is~\cite[Fact~3.2]{Kruskal}). Hence $\sin\gamma=1/(mn)$, and $v+w$ is primitive with direction between
them, so $|v+w|>Q$. Since $\theta\le\gamma+10/\sqrt a$ and sine is $1$-Lipschitz,
\begin{equation}\label{eq:D}
\frac D{N^2}\le2A\sin\frac\gamma2+\frac{10\sqrt a}{N^2}\le2A\sin\frac\gamma2+\frac1{50},
\end{equation}
using $\sqrt a<2N^{3/2}$ and $N\ge10^6$. We show that the main term is at most $0.94$ in each of the next three ranges of $A$; the fourth is handled separately.

If $A>10$, then $mn\ge m+n-1\ge|v+w|-1>Q-1\ge11.5$, so $\cos(\gamma/2)>0.99$ and
$2A\sin(\gamma/2)=A/(mn\cos(\gamma/2))<A/(0.99(5A/4-1))<1/(0.99\cdot1.15)<0.88$.

If $1/\sqrt2\le A\le10$, then $Q=2A\ge\sqrt2$, so the diagonal directions are present and $v,w$ are not both of length
$1$; hence $1/m^2+1/n^2\le3/2$. Put $b=v\cdot w\ge0$. Using $m^2n^2-b^2=\det(v,w)^2=1$,
\[
\Bigl(2A\sin\frac\gamma2\Bigr)^2\le|v+w|^2\sin^2\frac\gamma2=\frac{1/m^2+1/n^2+2b/(m^2n^2)}{2+2b/(mn)}
\le1-\frac{1/2}{2+2b/(mn)}\le\frac78,
\]
since $mn\ge1$ and $b\le mn$. So the main term is at most $\sqrt{7/8}<0.94$.

If $1/2<A<3/5$, the main term is at most $2\cdot\frac35\sin\frac\pi4<0.85$.

In these three ranges~\eqref{eq:D} gives $D<N^2$. It remains to treat $3/5\le A<1/\sqrt2$. Here $D>N^2$ forces
$\sin(\theta/2)>1/(2A)>1/\sqrt2$, so $\theta>\pi/2$ and the untrimmed direction interval contains an axis direction.
At that tangency take the lattice line parallel to the axis at height $d$ with $r<d\le1+r$. Then
$S-W=(d-r)(2a-d-r)>0$ and $S\le2a(1+r)<4aA=W^2$, so both windows, on either side of the tangency, are longer than
$1$ and contain lattice points. The tangency splits the arc into two parts, the longer of which turns through at least
$\theta/2>4/\sqrt a$. A lattice point in the window on that side projects radially to a point strictly inside that
part, at angle between $0$ and $4/\sqrt a$ from the tangency. It is not the origin, whose projection is the start of
the arc. Again the arc comes within $r$ of a tree, a contradiction.
\end{proof}

\section{Where a quadratic reach would have to live}\label{sec:where}

Theorem~\ref{thm:main}(b) leaves open whether $B(1/N)=o(N^2)$. This section shows that an arc reaching a constant
times $N^2$ would need a radius within a factor $N^{o(1)}$ of $N^2$, and that for all radii outside a set of small
measure even a reach of $N^{2-\delta}$ is impossible.

\begin{theorem}\label{thm:large}
\textup{(a)} For every $\epsilon>0$ there is $\delta>0$ such that, for all sufficiently large $N$, no arc of radius
$a\ge N^{2+\epsilon}$ reaches distance $N^{2-\delta}$.

\textup{(b)} For every $c>0$ and all sufficiently large $N$, an arc of radius $a$ that reaches distance $cN^2$
satisfies
\[
\tfrac c2N^2\ \le\ a\ <\ N^2\exp\Bigl(\frac{100\log N}{\log\log N}\Bigr).
\]
\end{theorem}

\begin{theorem}\label{thm:almostall}
There is an absolute constant $\delta>0$ such that, for all sufficiently large $N$, the radii $a$ for which some arc
of radius $a$ from the origin reaches distance $N^{2-\delta}$ lie in a set of Lebesgue measure at most $N^{2-\delta}$.
\end{theorem}

Theorem~\ref{thm:almostall} allows every direction at each radius outside the small set. It says nothing about single
exceptional radii, so it does not give $B(1/N)=o(N^2)$.

\emph{Setting.} As in Section~\ref{sec:upper}, an arc of radius $a$ and centre $C$ (so $|C|=a$) that reaches distance
$D$ has an outbound part, up to distance $D$, that meets no tree and turns through $\theta\le\pi$ with
$D=2a\sin(\theta/2)$. So $\theta\ge D/a$, and $D\le2a$. Put $A=a/N^2$. If $D\ge2N$, the Minkowski argument at the
start of Section~\ref{sec:upper} gives $a<4N^3$, because it finds a tree met before distance $L+r<2N$. We now work with
\emph{outward normals}: for a primitive integer vector $u$ of length $q$ put $F_u=C\cdot u+aq$, the largest value of
$u\cdot z$ on the closed disc bounded by the circle, attained where the outward normal of the circle is parallel to $u$.
Let $I'$ be the interval of outward normal directions along the outbound arc with $5/\sqrt a$ removed from each end.
Lemma~\ref{lem:annulus}, rotated through a right angle, says that when $A>10$ the interval $I'$ contains the direction
of no primitive vector of length at most $5A/4$.

\begin{lemma}\label{lem:window}
Suppose $a\ge16$, $0<r\le1/2$ and $\theta>10/\sqrt a$. Let $u$ be a primitive vector of length $q$ whose direction lies in $I'$,
and put $t=\{F_u\}$, $d=t/q$, $S=2ad-d^2+r^2$ and $W=2ar$. If $q^2<4W$ and $q^2S\le W^2$, then the arc meets a tree.
\end{lemma}

\begin{proof}
The lattice lines $u\cdot z=j$ ($j\in\mathbb Z$) are perpendicular to $u$, $1/q$ apart, with lattice points spaced
$q$ along each. The first of them inside the supporting line $u\cdot z=F_u$ is $u\cdot z=\lfloor F_u\rfloor$, at
depth $d<1/q$. This is the configuration in the proof of Lemma~\ref{lem:annulus} with $v$ the tangent direction, a
rotation of $u$, and $m=q$. That proof used the bound $m\le Q$ only to obtain $4W>m^2$ and $m^2S\le W^2$. Its last paragraph needs only
$S+W<4a$, height $1<a/2$, the trimming, and $2\sqrt a/\pi>r$; these hold here because
$S+W\le2a+r^2+2ar<4a$ for $r\le1/2$, and $a\ge16$.
\end{proof}

Most of the gains below come from forcing $t=\{F_u\}$ to be small for some $u$ much longer than $A$; one case works
with lattice rows directly. The tool for
Theorem~\ref{thm:large} is a form of van der Corput's method of high derivatives, with an order that may grow slowly.
Arias de Reyna~\cite{ADR} gives an explicit $d$-th derivative estimate whose constants are bounded uniformly in $d$;
we give a self-contained proof of the form we need.
Write $e(x)=e^{2\pi ix}$.

\begin{lemma}\label{lem:vdc}
Along a sequence $N\to\infty$, let
\[
\exp\Bigl(\frac{100\log N}{\log\log N}\Bigr)\le X\le N,\qquad p=\Bigl\lceil\frac{4\log N}{\log X}\Bigr\rceil,\qquad k=p+1,
\qquad\rho=X^{-1/(100k2^k)}.
\]
Let $f$ be smooth on an interval $\mathcal I$ of length $X^{1+o(1)}$, with $f^{(k)}$ monotone, of constant sign, and
$|f^{(k)}|=N^2X^{-k+o(1)}$ uniformly on $\mathcal I$. Then, for all large $N$ in the sequence, some integer
$n\in\mathcal I$ has $\rho<\{f(n)\}<3\rho$.
\end{lemma}

\begin{proof}
Since $p\le0.04\log\log N+1$, we have $k=X^{o(1)}$, $\log p=o\bigl((\log X)/k\bigr)$ and $\rho\to0$. Let $L$ be the
number of integers in $\mathcal I$, and fix $1\le j\le X^{1/16}$. Put
\[
H=\bigl\lfloor X\,(X^{1/2}/N^2)^{1/p}\bigr\rfloor.
\]
Because $4\log_XN\le p\le5\log_XN$, the quantity inside the floor lies between $X^{1/2}$ and $X^{7/10}$.

\emph{Differencing.} Let $b_n$ be complex numbers with $|b_n|\le1$, supported on at most $L$ consecutive integers.
Shifting does not change a total, so $\sum_nb_n=H^{-1}\sum_n\sum_{\ell=1}^Hb_{n+\ell}$, where at most $L+H\le2L$
values of $n$ contribute. Cauchy--Schwarz and expansion give
\[
\Bigl|\frac1L\sum_nb_n\Bigr|^2\le\frac2H+\frac4H\sum_{\ell=1}^{H-1}\Bigl|\frac1L\sum_nb_{n+\ell}\overline{b_n}\Bigr|,
\]
the first term from the diagonal and the second from pairs of shifts at distance $\ell$, of which there are at most
$H$. Start with $b_n=e(jf(n))$ on $\mathcal I$ and apply this $p$ times, each new shift $\ell_i$ running over
$1,\dots,H$. After $i$ steps the summand is $e(j\Delta_{\ell_1}\cdots\Delta_{\ell_i}f(n))$ on the integers $n$ for
which all shifted arguments lie in $\mathcal I$, always normalised by $L$. Let $E_i$ be the average over
$(\ell_1,\dots,\ell_i)\in[1,H]^i$ of the absolute value of this normalised sum. Averaging the last display and using
Cauchy--Schwarz on the average,
\[
E_i^2\le2/H+4E_{i+1}\qquad(0\le i<p).
\]

\emph{The last step.} After $p$ differences the phase is $g(n)=j\Delta_{\ell_1}\cdots\Delta_{\ell_p}f(n)$, and
\[
g'(n)=j\int_{[0,\ell_1]\times\dots\times[0,\ell_p]}f^{(k)}(n+s_1+\dots+s_p)\,ds,
\]
which is monotone in $n$ and of constant sign. If every $\ell_i\ge HX^{-1/(16k)}$, then $\ell_1\cdots\ell_p$ lies between $H^pX^{-1/16}$ and $H^p$,
and $H^p=(1+o(1))X^{p+1/2}/N^2$. With $1\le j\le X^{1/16}$ this puts $|g'|$ between $X^{-9/16+o(1)}$ and
$X^{-7/16+o(1)}$, so between $X^{-0.6}$ and $X^{-0.4}$. Replacing $g$ by $-g$ if necessary, $g$ increases, and the
increments $u_n=g(n+1)-g(n)$ are monotone and lie in $[X^{-0.6},X^{-0.4}]$. Write
\[
e(g(n))=c_n\bigl(e(g(n))-e(g(n+1))\bigr),\qquad c_n=\frac1{1-e(u_n)}=\frac12+\frac i2\cot(\pi u_n).
\]
Summing by parts, the sum of $e(g(n))$ over an interval is at most $2\max|c_n|+\sum|c_{n+1}-c_n|+1=O(X^{0.6})$, because the real part of
$c_n$ is constant and the imaginary part is monotone of size $O(X^{0.6})$ (the Kusmin--Landau argument). The
remaining tuples, with some $\ell_i<HX^{-1/(16k)}$, form a fraction at most $pX^{-1/(16k)}$ and contribute at most
that. So
\[
E_p\le pX^{-1/(16k)}+O(X^{0.6}/L)\le X^{-1/(20k)}
\]
for large $N$, since $L=X^{1+o(1)}$ and $\log p=o((\log X)/k)$.

\emph{Back up.} We show $E_i\le8X^{-1/(20k2^{p-i})}$ by downward induction. It holds for $i=p$. If it holds for
$i+1$, then, since $2/H\le2X^{-1/2}\le2X^{-1/(20k2^{p-i-1})}$,
\[
E_i^2\le(2+32)X^{-1/(20k2^{p-i-1})}\le\bigl(8X^{-1/(20k2^{p-i})}\bigr)^2.
\]
At $i=0$, as $2^p=2^k/2$, this reads $|L^{-1}\sum_{n\in\mathcal I}e(jf(n))|\le8X^{-1/(10k2^k)}=8\rho^{10}$, for
every $1\le j\le X^{1/16}$, and by conjugation for $-X^{1/16}\le j\le-1$.

\emph{Detection.} Let $G$ be the $1$-periodic triangular function of height $1$, positive exactly on $(\rho,3\rho)$ modulo $1$
and peaked at $2\rho$. Its Fourier coefficients are $\hat G(0)=\rho$ and $|\hat G(j)|\le\min(\rho,1/(\pi^2\rho j^2))$,
since $G$ is the convolution of two indicator functions of intervals of length $\rho$, divided by $\rho$. So
$\sum_j|\hat G(j)|=O(1)$, and the coefficients with $|j|>X^{1/16}$ have total size at most $2/(\pi^2\rho\lfloor X^{1/16}\rfloor)=o(\rho)$,
since $\rho^2X^{1/16}\to\infty$. The Fourier series converges absolutely, so
\[
\frac1L\sum_{n\in\mathcal I}G(f(n))\ \ge\ \rho-O(\rho^{10})-o(\rho)\ >\ 0
\]
for large $N$. Some $n$ therefore has $G(f(n))>0$, that is $\rho<\{f(n)\}<3\rho$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
The lower bound in (b) is $D\le2a$. Suppose (a) fails for some $\epsilon>0$. Then for each $i$ there are arbitrarily
large $N$ with an arc of radius $a\ge N^{2+\epsilon}$ reaching $N^{2-1/i}$. Choosing one such $N\ge i$ for each $i$, increasing,
gives a sequence $N\to\infty$ with $A\ge N^\epsilon$ and $D\ge N^{2-o(1)}$; call this the first case. If the upper
bound in (b) fails for some $c>0$, there is a sequence with $D\ge cN^2$ and $A\ge\exp(100\log N/\log\log N)$; call
this the second case. In both cases $D\ge2N$ eventually, so $A<4N$, and we may pass to a subsequence along which
$\log A/\log N\to\alpha\in[0,1]$, with $\alpha\ge\epsilon$ in the first case. We derive a contradiction.

\emph{The gap.} Since $\sqrt a\le2N^{3/2}$ and $D\ge N^{2-o(1)}$, we have $\sqrt a/D\to0$, so $10/\sqrt a=o(\theta)$
and $|I'|=(1-o(1))\theta\ge(1-o(1))D/a$. As $A>10$ eventually, $I'$ contains no primitive direction of length at
most $A$. The axis directions have length $1\le A$, so $I'$ lies in the gap between two consecutive primitive
directions of length at most $A$, bounded by vectors $v,w$ with $\det(v,w)=\pm1$ and $|v+w|>A$, as in the proof of
Theorem~\ref{thm:main}(b). Let $v$ be the shorter and $m=|v|$. Then $|w|\ge|v+w|/2>A/2$, and the gap angle $\gamma\le\pi/2$
satisfies $\gamma\le\frac\pi2\sin\gamma=\frac\pi{2m|w|}<\frac\pi{mA}$. Comparing with $|I'|\le\gamma$ and
$D/a=D/(AN^2)$ gives $m=N^{o(1)}$ in the first case and $m\le2\pi/c$ in the second. Measure angles $\phi$ from $v$
towards $w$ and let $J$ be the middle third of $I'$. For $\phi\in J$ both $\phi$ and $|J|$ lie between
$(1-o(1))D/(3a)$ and $\pi/(mA)$, so
\begin{equation}\label{eq:J}
\phi,\ |J|\ =\ A^{-1}N^{o(1)}\ \text{in the first case},\qquad \phi,\ |J|\ \asymp_c\ A^{-1}\ \text{in the second}.
\end{equation}

\emph{Case $\alpha<1$.} Take $X=A$; it lies in the range of Lemma~\ref{lem:vdc} for large $N$, and in the first case
$N^{o(1)}=X^{o(1)}$. For real $x\ge0$ put $u_x=w+xv$. Then $\det(v,u_x)=\det(v,w)=\pm1$, so $u_x$ is primitive for
integer $x$, and as $x$ runs from $0$ to $\infty$ the direction of $u_x$ sweeps the gap from $w$ to $v$, with
\[
\sin\phi=\frac1{m|u_x|},\qquad\Bigl|\frac{d\phi}{dx}\Bigr|=\frac1{|u_x|^2}.
\]
By~\eqref{eq:J}, $|u_x|=X^{1+o(1)}$ for $\phi\in J$ (and $|u_x|\asymp_cX$ in the second case), so the set
$\mathcal I$ of $x$ with direction in $J$ is an interval of length $|J|\cdot X^{2+o(1)}=X^{1+o(1)}$. Let
$f(x)=F_{u_x}=C\cdot u_x+a|u_x|$. With $s=x+(v\cdot w)/m^2$ we have $|u_x|^2=m^2s^2+m^{-2}$, because
$m^2|w|^2-(v\cdot w)^2=\det(v,w)^2=1$, and $s=|u_x|\cos\phi/m=X^{1+o(1)}$ is positive. Expanding,
\[
|u_x|=ms\sqrt{1+m^{-4}s^{-2}}=ms+\sum_{i\ge1}\binom{1/2}{i}m^{1-4i}s^{1-2i}.
\]
The linear terms of $f$ do not contribute to derivatives of order $l\ge2$. For such $l$ the $i$th term, differentiated
$l$ times, has absolute value $\bigl|\binom{1/2}i\bigr|m^{1-4i}(2i-1)(2i)\cdots(2i+l-2)s^{1-2i-l}$, and the ratio of
the $(i+1)$th to the $i$th is at most $m^{-4}s^{-2}(2i+l-1)(2i+l)/\bigl((2i-1)2i\bigr)\le(l+2)^2/s^2$. For
$l\in\{k,k+1\}$ this is $o(1)$, as $k=X^{o(1)}$, so the first term dominates and
\[
f^{(l)}(x)=(1+o(1))\,a\,\frac{(-1)^l\,l!}{2m^3s^{l+1}}\qquad(l=k,k+1).
\]
Hence $f^{(k)}$ has constant sign and is monotone, and
\[
|f^{(k)}|=N^2X\cdot k!\,m^{-3}X^{-k-1+o(1)}=N^2X^{-k+o(1)}.
\]
Here
$k!\,m^{-3}=X^{o(1)}$: in the first case $k\le4/\epsilon+2$ is bounded and $m=X^{o(1)}$, and in the second $m=O_c(1)$,
$s\asymp_cX$ (so $(s/X)^{k+1}=X^{o(1)}$) and $k\log k=o(\log X)$. Lemma~\ref{lem:vdc} gives an integer $x\in\mathcal I$ with $t=\{f(x)\}<3\rho$. Put
$u=u_x$ and $q=|u|$. Then $q^2/(4W)=q^2/(8AN)\to0$, because $q^2=A^{2+o(1)}$ and $A=N^{\alpha+o(1)}$ with $\alpha<1$
(in the second case $q\asymp_cA$, so $q^2/(AN)\asymp_cA/N\to0$). And
\[
q^2S\le2aqt+q^2/N^2\le6aq\rho+q^2/N^2=o(4aA)=o(W^2),
\]
because $q\rho/A\to0$: in the first case $q/A=X^{o(1)}$ and $\rho\le X^{-c}$ for a constant $c>0$, since $k$ is
bounded; in the second $q/A$ is bounded and $\rho\to0$. Lemma~\ref{lem:window} now says the arc meets a tree, a
contradiction.

\emph{Case $\alpha=1$.} Now $A=N^{1+o(1)}$, $a=N^{3+o(1)}$, and $\phi=N^{-1+o(1)}$ on $J$. Take $X=N$, so $p=4$, $k=5$ and
$\rho=N^{-1/16000}$. Use the lattice lines of $v$ itself. Let $e_\perp$ be the unit vector perpendicular to $v$ on the
side of $w$, let $v^\perp=me_\perp$, an integer vector, and choose $b\in\mathbb Z^2$ with $v\cdot b=1$. The lattice
points with $v\cdot z=j$ are $jb+\mathbb Zv^\perp$, so their coordinates along $e_\perp$ are $je_\perp\cdot b+m\mathbb
Z$. The point of the circle with outward normal $n(\phi)=\cos\phi\,v/m+\sin\phi\,e_\perp$ is $P=C+an(\phi)$, and
$v\cdot P=C\cdot v+am\cos\phi$ decreases as $\phi$ increases. For real $j$ in the interval $\mathcal J$ of values
taken on $J$, the circle meets the line $v\cdot z=j$ at the point with
\[
d=a(1-\cos\phi)=a+\frac{C\cdot v-j}m,\qquad e_\perp\cdot P=e_\perp\cdot C+\sqrt{2ad-d^2}.
\]
Put $f(j)=\bigl(e_\perp\cdot C+\sqrt{2ad-d^2}-je_\perp\cdot b\bigr)/m$. Here $d=N^{1+o(1)}$, and $|\mathcal J|=\int_Jam\sin\phi\,d\phi=N^{1+o(1)}$.
Writing $\sqrt{2ad-d^2}=\sqrt{2a}\,d^{1/2}(1-d/(2a))^{1/2}$ and using $d/a\to0$, the $l$th derivative in $d$ is
$(1+O_l(d/a))\sqrt{2a}\,\tfrac12(\tfrac12-1)\cdots(\tfrac12-l+1)\,d^{1/2-l}$, and each derivative in $j$ brings a
factor $-1/m$. So $f^{(5)}$ and $f^{(6)}$ have constant signs and $|f^{(5)}|=\sqrt a\,d^{-9/2}m^{-6}N^{o(1)}=N^{-3+o(1)}=N^2X^{-5+o(1)}$.
Lemma~\ref{lem:vdc} gives an integer $j\in\mathcal J$ with $\rho<\{f(j)\}<3\rho$, hence a lattice point $z=P-he_\perp$ on the
line $v\cdot z=j$ with $0<h<3m\rho=N^{-1/16000+o(1)}$. Since $|z-C|^2=a^2-2ah\sin\phi+h^2$,
\[
\bigl||z-C|-a\bigr|\le\frac{2ah\sin\phi+h^2}a=N^{-1-1/16000+o(1)}<r.
\]
The nearest point of the circle to $z$ has normal within angle $O(h/a)$ of $n(\phi)$, well inside the margin
$|I'|/3$, so it lies on the outbound arc away from its start. Thus $z$ is not the origin, and the arc meets the tree at $z$, a
contradiction.
\end{proof}

For Theorem~\ref{thm:almostall} the phases $\{F_u\}$ come from many vectors $u$ of the same size at once, and the
radius is averaged instead. Let $Y\to\infty$ and work in one \emph{cell}: one of $\lceil2\pi Y^{0.03}\rceil$ equal
arcs partitioning the circle of directions, each of length between $Y^{-0.03}/2$ and $Y^{-0.03}$.

\begin{lemma}\label{lem:select}
For all large $Y$, every cell contains the directions of $K=\lceil Y^{1.85}\rceil$ primitive vectors
$v_1,\dots,v_K$ with $Y\le|v_i|\le2Y$ whose squared lengths have pairwise distinct squarefree parts.
\end{lemma}

\begin{proof}
The sector $R$ of the cell between radii $Y$ and $2Y$ has area $V\asymp Y^{1.97}$ and a boundary of length $O(Y)$. For
$d\ge1$ the number of lattice points in $R/d$ is $V/d^2+O(Y/d+1)$, since unit squares about lattice points match the
region except in a boundary strip of bounded width. Subtracting the multiples of $d=2,\dots,2Y$, and using
$\sum_{d\ge2}d^{-2}<3/4$, leaves at least $V/4-O(Y\log Y)$ primitive vectors.

Every integer $s\le4Y^2$ is $|z|^2$ for at most $4\cdot2^{\omega(s)}=Y^{o(1)}$ primitive vectors $z$. Indeed, for
such $z=(x,y)$ no prime divides both $x$ and $s$, so $y\equiv\lambda x\pmod s$ with $\lambda^2\equiv-1\pmod s$; this
forces $4\nmid s$, and there are at most $2^{\omega(s)}$ such $\lambda$ by the Chinese remainder theorem and Hensel
lifting. Two vectors with the same $\lambda$ have determinant divisible by $s$ and at most $s$ in absolute value, so
they are parallel or perpendicular, giving at most four vectors per $\lambda$. Finally $\omega(s)=o(\log s)$, since the
product of $j$ distinct primes is at least $j!$.

Write $|z|^2=b^2d'$ with $d'$ squarefree. The integers $s\le4Y^2$ with $b>Y^{0.05}$ number at most
$\sum_{b>Y^{0.05}}4Y^2/b^2=O(Y^{1.95})$, so discarding them removes $O(Y^{1.95+o(1)})$ vectors and leaves
$\gg Y^{1.97}$. Among the rest, a given $d'$ arises from at most $Y^{0.05}$ values of $s$, hence from at most
$Y^{0.05+o(1)}$ vectors. So at least $Y^{1.92-o(1)}\ge K$ distinct squarefree parts occur; take one vector for each
of $K$ of them.
\end{proof}

Lemmas~\ref{lem:radical} and~\ref{lem:moment} follow Hughes and Rudnick~\cite[Lemmas~6--8]{HR}, who use the same
product over signs and the linear independence of square roots to compare moments for lattice points in thin annuli;
here the extra point is uniformity in the $K$ vectors of one cell.

\begin{lemma}\label{lem:radical}
Let $v_1,\dots,v_K$ be as in Lemma~\ref{lem:select}. If $c_1,\dots,c_K$ are integers, not all zero, at most $16$ of
them nonzero, and all of absolute value at most $16Y^{50}$, then $\bigl|\sum_ic_i|v_i|\bigr|\ge Y^{-52\cdot2^{16}}$
for large $Y$.
\end{lemma}

\begin{proof}
Write $|v_i|=b_i\sqrt{d_i}$ with $d_i$ squarefree and distinct. Square roots of distinct squarefree positive integers
are linearly independent over $\mathbb Q$~\cite{Besicovitch}, so, with $e_i=c_ib_i$ and the $n\le16$ indices where
$c_i\ne0$, every sum $\sum_i\varepsilon_ie_i\sqrt{d_i}$ with signs $\varepsilon_i=\pm1$ is nonzero. The polynomial
$\prod_{\varepsilon\in\{\pm1\}^n}\bigl(\sum_i\varepsilon_ie_iy_i\bigr)\in\mathbb Z[y_1,\dots,y_n]$ is unchanged when
any $y_i$ is replaced by $-y_i$, which only permutes the factors. So it is a polynomial in $y_1^2,\dots,y_n^2$ with
integer coefficients, and its value at $y_i=\sqrt{d_i}$ is a nonzero integer. Each factor has absolute value at most
$16\cdot16Y^{50}\cdot2Y\le Y^{52}$, so the factor with $\varepsilon=(1,\dots,1)$ has absolute value at least
$Y^{-52(2^n-1)}$.
\end{proof}

\begin{lemma}\label{lem:moment}
Let $h=Y^{-1.03}$, and let $g$ be the $1$-periodic triangular function of height $1$, positive exactly on $(h,3h)$ modulo $1$
and peaked at $2h$, so its mean is $h$. Fix a cell with its vectors $v_1,\dots,v_K$, a point $C_0\in\mathbb R^2$, and
an interval $I$ of length $U\ge Y^{2\cdot10^8}$, and put $Z(a)=\sum_{i=1}^K\bigl(g(C_0\cdot v_i+a|v_i|)-h\bigr)$.
Then $U^{-1}\int_IZ(a)^{16}\,da\le c_0(Kh)^8$ for an absolute constant $c_0$ and all large $Y$.
\end{lemma}

\begin{proof}
Compare with independent uniform phases $\vartheta_1,\dots,\vartheta_K$ modulo $1$ in place of $C_0\cdot
v_i+a|v_i|$. Expanding the sixteenth power, a $16$-tuple of indices in which some index occurs once has expectation
$0$. A tuple with $j\le8$ distinct indices, each occurring at least twice, has expectation at most $(2h)^j$ in
absolute value, because $|g-h|\le1$ and $|g-h|$ has mean at most $2h$. There are $O(K^j)$ such tuples, and $Kh\ge Y^{0.82}\ge1$,
so the independent sixteenth moment is $O((Kh)^8)$.

Now truncate the Fourier series of each factor $g-h$ at $F=\lfloor Y^{50}\rfloor$. Its coefficients satisfy
$|\hat g(n)|\le\min(h,1/(\pi^2hn^2))$, so the error in sup norm is $O(1/(hF))=o(Y^{-40})$, and the error in a
product of $16$ factors is $o(Y^{-40})$ in both models. Fix an index tuple $(i_1,\dots,i_{16})$. The truncated product is
a sum of at most $(2F+1)^{16}\le Y^{816}$ terms, with $1\le|n_l|\le F$, $\prod_l\hat g(n_l)\,e\bigl(\sum_ln_l(C_0\cdot v_{i_l}+a|v_{i_l}|)\bigr)$,
each coefficient at most $1$ in size. Collect $c_i=\sum_{l:\,i_l=i}n_l$. If every $c_i=0$, the term is the same constant
in both models. Otherwise the frequency $\Lambda=\sum_ic_i|v_i|$ has $|\Lambda|\ge Y^{-52\cdot2^{16}}$ by
Lemma~\ref{lem:radical}, so the average of $e(\Lambda a)$ over $I$ is at most $1/(\pi|\Lambda|U)\le Y^{52\cdot2^{16}}/U$, while its
expectation in the independent model is $0$. As $U\ge Y^{2\cdot10^8}$, the two averages differ by $O(Y^{-40})$ for each
of the $K^{16}\le Y^{32}$ index tuples, and the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:almostall}]
Let $Y=N^{10^{-8}}$ and $\epsilon=10^{-10}$, so $Y^{0.01}=N^\epsilon$. Let $\delta_1$ be the $\delta$ of
Theorem~\ref{thm:large}(a) for this $\epsilon$, and $\delta=\min(\epsilon/2,\delta_1)$. An arc reaching
$D\ge N^{2-\delta}$ cannot have $a\ge N^{2+\epsilon}$, by Theorem~\ref{thm:large}(a), nor $a<N^{2-\epsilon}$, since
$D\le2a$. So
\begin{equation}\label{eq:range}
Y^{-0.01}\le A\le Y^{0.01},\qquad D\ge N^2Y^{-0.01}.
\end{equation}

Consider an arc satisfying~\eqref{eq:range}; it has $a\ge16$ and $\theta>10/\sqrt a$ for large $N$, so Lemma~\ref{lem:window} is available. Its turn is $\theta\ge D/a\ge Y^{-0.02}$, so the middle third of $I'$
has length at least $Y^{-0.02}/4\ge2Y^{-0.03}$ and contains a whole cell. Let $v$ be primitive with direction in that
cell, $Y\le|v|\le2Y$ and $0<\{F_v\}<4h$. Then Lemma~\ref{lem:window} applies with $q=|v|$: $q^2\le4Y^2<8AN=4W$, and
\[
q^2S\le2aqt+q^2/N^2\le16aY^{-0.03}+4Y^2/N^2<4aY^{-0.01}\le4aA=W^2.
\]
So such a $v$ kills the arc.

Let $I=[0,N^2Y^{0.01}]$, which contains every radius in~\eqref{eq:range}, and has length $U\ge N^2=Y^{2\cdot10^8}$.
Let $\mathcal G\subset[0,1)^2$ be a grid of mesh $h/(10Y)$, with at most $Y^{4.07}$ points. For each $C_0\in\mathcal G$
and each cell, the set of $a\in I$ for which no selected $v_i$ of the cell has $\{C_0\cdot v_i+a|v_i|\}\in(h,3h)$
has $Z(a)=-Kh$ throughout, so by Lemma~\ref{lem:moment} and Chebyshev's inequality its measure is at most
$c_0U(Kh)^{-8}\le c_0UY^{-6.56}$. Let $E$ be the union of these sets over the grid and the $\lceil2\pi Y^{0.03}\rceil$ cells:
\[
|E|\le Y^{4.07}\cdot7Y^{0.03}\cdot c_0UY^{-6.56}\le UY^{-2.4}.
\]
Take $a\in I\setminus E$ and any centre $C$ with $|C|=a$, and the cell inside the middle third of $I'$ for an arc
satisfying~\eqref{eq:range}. Choose $C_0\in\mathcal G$ within $h/(10Y)$ in each coordinate of $C-\lfloor C\rfloor$
(coordinatewise). Since $a\notin E$, some selected $v_i$ in that cell has $\{C_0\cdot v_i+a|v_i|\}\in(h,3h)$. As
$C\cdot v_i\equiv(C-\lfloor C\rfloor)\cdot v_i\pmod1$ and $|(C-\lfloor C\rfloor-C_0)\cdot v_i|\le\frac h{10Y}\cdot2\sqrt2\,Y<h$,
we get $0<\{F_{v_i}\}<4h$, and the arc meets a tree. So every radius that carries an arc reaching $N^{2-\delta}$ lies
in $E$, of measure at most $N^2Y^{0.01-2.4}<N^2Y^{-2}=N^{2-2\cdot10^{-8}}<N^{2-\delta}$.
\end{proof}

\begin{remark}
Nothing in the last proof used where $I$ lies. With $Y=N^{\lambda/(2\cdot10^8)}$ and $\epsilon=\lambda/(2\cdot10^{10})$,
the same argument shows, for each fixed $0<\lambda\le2$ and some $\delta=\delta(\lambda)>0$, that these radii occupy
at most a fraction $N^{-\delta}$ of every interval of length at least $N^\lambda$.
\end{remark}

\section{What is left}

Together with~\cite{v1},
\[
\frac1r\exp\Bigl(\Bigl(\frac{\log2}3-o(1)\Bigr)\frac{\log(1/r)}{\log\log(1/r)}\Bigr)\ \le\ B(r)\ \le\ \frac1{r^2}
\qquad(r\le10^{-6}).
\]
The gap is still between exponent $1$ and exponent $2$. On the lower side, the construction of
Section~\ref{sec:circle} gains a factor $H$, and squares modulo $M$ with gaps of size a power of $M$ would give a
fixed power of $1/r$; the sign-pattern argument yields only $2^k=M^{o(1)}$. On the upper side, the method of
Section~\ref{sec:upper} loses most for radii of order $1/r^2$, where only boundedly many primitive directions force a
collision, and it treats one lattice line at a time. Section~\ref{sec:where} removes large radii and almost all radii
of order $1/r^2$, so $B(r)=o(1/r^2)$ now turns on single exceptional radii $a=r^{-2+o(1)}$, at which every one of the
averaging arguments above is silent.

\begin{conjecture}
$B(r)=r^{-1-o(1)}$ as $r\to0$.
\end{conjecture}

The evidence for the conjecture is only that our constructions gain subpolynomially. The arcs found in~\cite{v1}
for $1/r\le20$ are too small to separate the possibilities.

\paragraph{Verification.} Two Python programs in the repository below reproduce the computations quoted in the
text; each exits with a nonzero status on any failure. The first recomputes the gaps $H(M,t)$ for $(M,t)=(105,19)$,
$(1155,37)$ and $(255255,394)$ by direct enumeration of $j$, certifies the travelled branch of the circle of
Lemma~\ref{lem:circle} for $(M,t,H)=(105,19,6)$ and $(1155,37,15)$ in exact rational arithmetic, and rejects the
instance $(105,1,6)$, where the gap is overstated and the branch does meet a tree. It also checks the fixed numerical
inequalities of Section~\ref{sec:upper} and the exponent arithmetic of Section~\ref{sec:where} exactly over the
rationals (fifteen facts for Section~\ref{sec:upper}, and for Section~\ref{sec:where} the exponent arithmetic with finite samples of the parameters); these checks do not replace the proofs, which are asymptotic. The second searches for large gaps $H(M,t)$
and certifies them by intersecting sets of local squares. A Lean~4 formalisation (Mathlib, no \texttt{sorry},
standard axioms only, nothing cited) defines arcs, discs and survival. It proves Lemma~\ref{lem:circle} for integer
$H$, in the form that an arc survives to distance $NH/32$ (a bound on $B$ needs $B$ finite, which Lean does not
have), without the hypotheses that $M$ is squarefree and $t$ a unit (the gap condition implies both), and it proves
that for every $k\ge4$ and all admissible primes some unit $t$ has gap at least $2^{k-4}$, which is
Lemma~\ref{lem:patterns} for one $t$ (every unit with the same Legendre symbols differs from it by the square of a unit,
so has the same gap). It also proves that for every fixed $C$ and all large $N$ some arc reaches $N(\log N)^C$, with
the primes supplied by Bertrand's postulate in place of Lemma~\ref{lem:primes}; the constants $(\log2)/5$ and
$(\log2)/3$ are not formalised. For Section~\ref{sec:upper} it proves the annulus criterion, the window-length bounds in the case $0<W\le S$,
the Farey identity with its bound $7/8$, and the offset and trimming bounds, but not the geometric reduction, so
part (b) of Theorem~\ref{thm:main} is not proved in Lean. Section~\ref{sec:where} is not formalised. Eighteen proof-sensitivity tests, each changing a constant or a hypothesis of a formal statement,
all make the formalisation fail to compile; their logs are in the repository (\texttt{lean/mutation-logs}).
Everything is at \url{https://github.com/jvvk/mathematics/tree/main/boomerangs-polya-orchard}.

\paragraph{Acknowledgements.} Joseph O'Rourke asked the question~\cite{MO}. The new arguments of
Sections~\ref{sec:circle}--\ref{sec:upper} were found by OpenAI's Codex (GPT-6.3) working from the first version of
this note (Theorem~\ref{thm:small} had been sketched by Lucia~\cite{Lucia}), and those of Section~\ref{sec:where} by a second Codex run working from the first draft of this version. Every step was then checked independently by Anthropic's Claude (Opus~5.5) and by a separate Codex run,
and Claude drafted this text. Codex referee reads pointed to~\cite{PS}, \cite{Kruskal}, \cite{Lucia}, \cite{HR} and~\cite{ADR}. The author takes responsibility for the content.

{\raggedright

}

\bigskip
\noindent Vamshi Jandhyala, London, UK.

\end{document}